\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,geometry,microtype,enumitem,array,longtable,xcolor,fancyhdr}
\definecolor{ink}{HTML}{183D51}
\definecolor{sea}{HTML}{006558}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A weighted exclusion of primitive fourth-full sums},pdfauthor={Xiru An},pdfsubject={The Lean proof of Erdos problem 939}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\Delta}
\newcommand{\pin}{ef6d003ba59eb2b1a5abf2c86fd9672a4c4e1daf}
\newcommand{\repo}{https://github.com/dawncx0825/jsp-000780-erdos-939-lean}
\newcommand{\reflean}[3]{\href{\repo/blob/\pin/#1.lean\#L#2}{\textsf{\footnotesize [L#3]}}}
\newcommand{\ep}{\href{https://www.erdosproblems.com/939}{Erd\H{o}s problem 939}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\color{sea} NUMBER THEORY\quad / \quad ERD\H{O}S PROBLEM 939}\par
\vspace{9pt}
{\raggedright\LARGE\bfseries\color{ink}A weighted exclusion of primitive fourth-full sums\par}
\vspace{6pt}
\noindent{\large A mathematical companion to the Lean proof\par}
\vspace{12pt}
\noindent Xiru An\hfill 17 December 2026\par
\vspace{4pt}\hrule
\begin{abstract}
We determine when $r-2$ distinct positive $r$-full integers of collective gcd one can have an $r$-full sum. The obstruction at $r=4$ follows from a weighted height inequality and a finite exclusion. The weight penalizes the fourth-power-free part of each candidate. A second inequality, applied to the roots of two odd squares, bounds their separation. The remaining odd sums fall into fourteen residue and type classes. We give the proof at \href{\repo/commit/\pin}{\texttt{ef6d003ba59e}}, including the arguments that justify discarding candidates in the finite calculations.
\end{abstract}
\section{The classification and its positive cases}
A positive integer $n$ is $r$-full if $p^r\mid n$ for every prime $p\mid n$. In particular, $1$ is $r$-full. Let $\mathcal S_r$ consist of the sets of $r-2$ distinct positive $r$-full integers whose gcd is one and whose sum is $r$-full. The gcd is taken over the whole set. For example, two members may share the prime 2. \reflean{Erdos939PowerfulSums/Defs}{23}{11}
\begin{theorem}\label{main}
For every integer $r\ge4$, $\mathcal S_r$ is nonempty exactly when $r\ge5$. It is infinite for $r\ge6$. For any $r\ge4$ there are no positive coprime $r$-full integers $a,b$ with $a+b$ also $r$-full, even if equality of the summands is allowed.
\end{theorem}
Thus the universal existence question in \ep\ has a negative answer. The universal finiteness question also has a negative answer. We leave finiteness at $r=5$ undecided.

The critical assertion is the impossibility of
\begin{equation}\label{triple}
 0<a<b,\qquad (a,b)=1,\qquad c=a+b,\qquad a,b,c\ \text{fourth-full}.
\end{equation}
Indeed $\mathcal S_4$ consists of two-element sets, which can be ordered uniquely. Conversely a solution gives such a set. \reflean{Reduction}{33}{19}
OpenAI already proved this exclusion \cite[Corollary 7.3]{beal}. We use its formal spectral machinery and give a different finite proof. The earlier note \cite{first} used a bound of $2^{42}$. Here we work up to $2^{74}$ and exploit varying weights within that range. The quantitative counting result of \cite[Theorem 2]{first} lies outside the present theorem.

\subsection{Three summands}
Cambie's example \cite{problem} is
\[
 2^8 3^{10}5^7+2^{12}23^6+11^5 13^5
 =3^7 61^5=1847132110287 .
\]
The three distinct terms have no common prime, and every displayed exponent is at least five. This proves the assertion at $r=5$. \reflean{Reduction}{6}{18}

\subsection{Splitting the linear term}
We give the construction in Yoo's formalization \cite{yoo}. It is useful to see how the coefficients enforce fullness without sacrificing distinctness. \reflean{Erdos939PowerfulSums/Binomial}{37}{9}
\begin{lemma}
For each integer $r\ge6$ and each $N\in\N$ some member of $\mathcal S_r$ has sum greater than $N$.
\end{lemma}
\begin{proof}
Let $O$ be the odd indices in $[1,r]$, put $k=\lfloor r/2\rfloor-2\ge1$ and $M=1+\cdots+k$. Make a list of pairs $(j_i,c_i)$ by taking
\[
 (1,2ri)\quad(1\le i\le k),\qquad
 \left(j,2\binom rj M^j\right)\quad(j\in O\setminus\{1\}).
\]
Write
\[
 B=2\prod_i c_i,\qquad Y=MB^r,\qquad a_i=c_i(B^{j_i})^r,
 \qquad L=N+Y+\max_i a_i+1.
\]
Take $q=1+LY$ and $X=q^r$. Then $X>L$, $(X,Y)=1$ and $B\mid Y$.
Set $A=(X-Y)^r$ and $v_i=a_iX^{r-j_i}$. By the two binomial expansions,
\begin{align*}
 A+\sum_i v_i
 &= (X-Y)^r+\sum_{j\in O}2\binom rj Y^jX^{r-j}\\
 &= (X+Y)^r>N .
\end{align*}
In the first equality the $k$ coefficients with $j_i=1$ contribute $2rM B^r$. \reflean{Erdos939PowerfulSums/Binomial}{18}{7}

Every prime of $c_i$ divides $B$, so $a_i$ is $r$-full. Products of $r$-full integers are $r$-full. This proves the assertion for the individual terms and the sum. The integer $A$ is coprime to $B$ and to $X$, hence to the first $v_i$. Each $v_i$ is divisible by $B>1$, so none equals $A$. Distinct powers of $X$ with coefficients in $[1,X)$ lie in disjoint intervals $[X^h,X^{h+1})$. At equal powers the coefficients are distinct by construction. \reflean{Erdos939PowerfulSums/Binomial}{30}{8}
The resulting set has $1+k+|O|-1=r-2$ members as required.
\end{proof}
Finitely many sets would have bounded sums. This proves infinitude. \reflean{Erdos939PowerfulSums/Binomial}{184}{10}

\section{How the height estimate weights the search}
\subsection{Two coordinates for a fourth-full integer}
Write $\nu_p$ for the exponent at $p$, and put
\[
 \D(n)=\prod_{p\mid n}p^{\nu_p(n)\bmod 4},\qquad W(n)=n\D(n)^2.
\]
Here the fourth power divided out of $n$ is the largest fourth power \emph{dividing} $n$. For example $\D(3^9)=3$.
\begin{lemma}\label{coordinates}
A positive fourth-full integer has a unique representation
\[
 n=h^4 i^5 j^6 k^7,\qquad ijk\ \text{squarefree},\quad h,i,j,k\ge1.
\]
Then $\D(n)=ij^2k^3$ and $W(n)=h^4 i^7 j^{10} k^{13}$. In particular $\D(n)^2\mid n$.
\end{lemma}
\begin{proof}
At each prime of exponent $4l+s$ with $0\le s<4$, put $l$ copies in $h$ if $s=0$. Otherwise put $l-1$ copies in $h$ and one in $i,j,k$ according as $s=1,2,3$. Fourth-fullness ensures $l\ge1$. The residue fixes the choice, and multiplication gives the two identities. One must allow $h$ to share prime factors with $ijk$. \reflean{Generate780}{46}{44} \reflean{Delta780}{62}{36}
\end{proof}

\subsection{The spectral input}
We state explicitly which consequence of the formal spectral inequality is used. Logs are natural and terminating decimals denote rationals. Use the square case of the cyclic inequality \cite{cyclic}, at $q=21/8$. Put
\[
 B(q)=2\log q+2\left(\frac{q}{q-1}\log q-\log(q-1)\right)-4.83 .
\]
For the families below, the finite-place minima are zero. If $A\ge9$ bounds the logarithm of the sum of the absolute values of the two coordinates at every complex embedding, the inequality gives
\begin{equation}\label{global}
 \sum_p g_p\log p\le A+\log 2+\max(0,\log |R|+B(q)).
\end{equation}
Here $R$ contains the ratios of the coordinates, avoids $0,1,-1$ and is closed under conjugation and inversion in our applications. The finitely supported $g_p$ must be lower bounds for the average of the admissible local gains at each embedding over $p$. This is the specialization with zero upper bound for the local minima in \texttt{Global}. The spectral inequality and its local comparison supply this input. \reflean{Global74}{5}{51}

Take any permutation $T,U,V$ of a triple in \eqref{triple}. All three are pairwise coprime. Choose signed integers $X,Y$ with absolute values $U,V$ and $X-Y=T$. They are nonzero and $X\ne -Y$ since equality of $U,V$ would force them both to be $1$ and $T=2$ in the sum case. Use square roots of $X,Y$, with both signs for the ratio. The two ratios and their inverses give $|R|\le4$. Their conjugates remain in $R$, and the finite minima vanish by coprimality. The archimedean cost is $\log(\sqrt U+\sqrt V)$. \reflean{Weighted}{209}{93} \reflean{Weighted}{49}{84} \reflean{Weighted}{129}{88}

\begin{lemma}\label{weighted}
Let $K=\D(T)$ and $A\ge\max(9,\log(\sqrt U+\sqrt V))$. Then
\begin{equation}\label{weight}
 .54622\log T+.09244\log K+\eta\log 2\le A+2.020 .
\end{equation}
One can take $\eta=0$ always. If $T$ is even one can take respectively $.578,.700,.790,.829$ when $\nu_2(T)$ is $4,5,6,\ge7$.
\end{lemma}
\begin{proof}
Write $m=\nu_p(T)$, $l=\nu_p(K)$. Then $l\le3$ and either $l=0$ or $m\ge4+l$. Use the paired local estimate for the fourth-degree fibre in \cite{cyclic}. For clarity the numerical criterion on its gain slope $j$ is
\[
 M\ge4,\quad j\le\frac56 d,\quad
 2j\le S_0(1,d)+S_{(\log2)/2}(1,d),\qquad d=1-1/M ,
\]
where $S_\sigma(c,d)=2(e^{-\sigma/2}\sqrt{q\,d(2c-d)}-c)/(q-1)$.
The local conditions include a derivative estimate. We spell this out to distinguish the inputs from a comparison of ordinary valuations alone. Normalize $v_p(p)=1$. A jet $D$ in \cite{cyclic} is an approximate derivation satisfying
\begin{align*}
 |D(z+w)-Dz-Dw|_p&\le\max(|z|_p,|w|_p),\\
 |D(zw)-zDw-wDz|_p&\le |z|_p|w|_p.
\end{align*}
The notation $J(z;a,b)$ here means $v_p(z)=a$ and $v_p(Dz)\ge b$ for every such jet. We use the integer, quotient and square-root estimates of the \href{\repo/tree/\pin/OAI/NumberTheory/Beal/Jets}{jet library}. For a nonzero integer of order $a$ the integer estimate gives $J(z;a,a-1)$, with derivative order at least zero for a unit. If $a=0$ or $a\ge4$, these bounds also give derivative order at least $a-a/4$. Thus both integer coordinates meet the local hypotheses with zero tax. Their difference has the estimate $J(X-Y;m,m-1)$.

For $m=0$ or $m\ge M$ the estimate gives the average gain $jm-\mathbf1_{p=2}$ as a lower bound. The minimum of the two coordinate orders is zero, as required. \reflean{Weighted}{196}{92} \reflean{Weighted}{105}{87}
The following choices satisfy the criterion. The accompanying \texttt{check\_numbers.py} checks the numerical margins using rational bounds for logarithms and radicals.
\[
\begin{array}{c|rrrr}
 l&0&1&2&3\\ \hline
 M&4&5&6&7\\
 j&.54638&.5675&.5789&.58584
\end{array}
\]
In each column $jm\ge .54622m+.09244l$, by checking the least positive $m$ and then comparing slopes. \reflean{Weighted}{269}{99}

For the improvement at $2$ when $T$ is even, $X,Y$ are odd. If $z^2=X/Y$, the orders of $z-1,z+1$ sum to $m$ and their minimum is $1$ since $m\ge4$ and their difference is $2$. Thus one is $m-1$ and the other is $1$. Switching from $z$ to $-z$ interchanges the near signs. In addition, the quotient estimate gives $J(z^2-1;m,m-1)$. The \href{\repo/blob/\pin/OAI/NumberTheory/Beal/Jets/Peel.lean\#L110}{square-root estimate} gives $J(z\mp1;m-1,m-2)$ at the near sign. The gain criterion for depth $H$ at $2$ allows $2f+S_\sigma(c,d)$ when $c\le H$, $0\le d\le\min(c,H-1)$, with $(f,\sigma)=(1,0)$ for the short sign and $(1/2,(\log2)/2)$ for the long one. The light estimate gives $2f+\min(0,H-1)$. These yield the following gains. \reflean{WildLocal}{13}{103} \reflean{WildLocal}{40}{104}
\[
\begin{array}{c|rrrr}
 m&4&5&6&\ge7\\ \hline
 G_s&2&2+.999&2+1.94&2+.6999(m-3)\\
 G_l&1+.526&1+1.053&1+1.57&1+.4121(m-2)
\end{array}
\]
For the short sign the available depth is $m-3$. At $4$ use the light estimate, then the active estimates with $(c,d)=(29/16,1),(3,2)$. For the long sign the depth is $m-2$ and the three active choices are $(10/7,1),(20/7,2),(4,3)$. The last column uses $(c,d)=(H,3H/4)$ and $(H,4H/5)$ respectively, by homogeneity of $S_\sigma$. Substitution gives
\[
 (G_s+G_l)/2\ge .54622m+.09244l+\eta-1 .
\]
For the last column use $l\le3$, check $m=7$ and compare slopes. \reflean{WildLocal}{72}{105}
Sum the gains in \eqref{global}, moving the baseline loss $\log 2$ to the right. The resulting cost is at most
$2\log 2+\max(0,\log4+B(q))\le2.020$.
The factorization identity $\sum_p\nu_p(n)\log p=\log n$ proves \eqref{weight}. \reflean{Weighted}{299}{100} \reflean{Strong}{272}{71}
\end{proof}

\subsection{Strict cutoffs}
Suppose $(\sqrt U+\sqrt V)^2\le RT$ with $R\ge1$. Then
\begin{equation}\label{budget}
 \tfrac12\log R+2.020-\eta\log2<.04622\,m\log2
 \quad\Longrightarrow\quad W(T)<2^m\qquad(m\ge52).
\end{equation}
Indeed if $W(T)\ge2^m$, then $W(T)\le T^2$ gives $\frac12\log(RT)\ge13\log2>9$. Apply \eqref{weight} with this last half-logarithm as $A$. Subtracting $\frac12\log T$ leaves $.04622\log W(T)$, a contradiction. \reflean{Ratio}{16}{52} \reflean{Strong}{323}{72}

For $T=c$ take $R=2$ by Cauchy's inequality. For $T=b$ use $a\le b$ and $c\le2b$, giving $R=59/10$ since $(1+\sqrt2)^2<59/10$. Here and below ``depth'' means $\nu_2(T)$. Direct substitution gives the exponents $m$ in the table.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Term & unrestricted & depth 4 & depth 5 & depth 6 & depth $\ge7$\\
\midrule
$c$ &74&62&59&57&56\\
$b$ &91&79&76&74&73\\
\bottomrule
\end{tabular}
\end{center}
Each bound is strict. In particular
\begin{equation}\label{three}
 W(c)<2^{74},\qquad W(b)<2^{91},\qquad a<2^{73}.
\end{equation}
The last assertion uses $2a<c$. \reflean{Apply}{19}{26} \reflean{Even780}{39}{39} \reflean{Even780}{62}{40}
We shall also need $W(b)<2^{72}$ when $b$ is even and $2a\le b$. Indeed $(\sqrt a+\sqrt c)^2/b\le(\sqrt{1/2}+\sqrt{3/2})^2<15/4$. The unadjusted exponent for this band is $84$. The even bonus saves at least $12$ bits since $.578>12\cdot.04622$. \reflean{Bands}{47}{28} \reflean{Even780}{85}{41}

\section{Eliminating an even sum}
Exactly one of $a,b,c$ is even, since they are pairwise coprime and $a+b=c$. The even term is divisible by $16$.
\begin{proposition}\label{even}
In \eqref{triple} the sum $c$ cannot be even.
\end{proposition}
\begin{proof}
In this case $a,b$ are odd and $c\le W(c)<2^{62}$. Write $F(H)$ for the list of positive fourth-full integers strictly below $H$, and $O_r(H)$ for its odd part of residue $r$ modulo $16$. To enumerate the integers of Lemma~\ref{coordinates}, successively choose $k,j,i$ with
$k^7\le H-1$, $j^6k^7\le H-1$, $i^5j^6k^7\le H-1$, and finally $h$ with $h^4i^5j^6k^7\le H-1$. Restricting to odd numbers permits steps of two. Since an odd fourth power is $1$ modulo $16$, the coefficient already fixes the residue. \reflean{Shape62}{62}{148} \reflean{C62OddCover}{12}{123}

For the even values instead form pairs
\[
 (C,D)=(i^5j^6k^7,i^7j^{10}k^{13}),\qquad D\le2^{62}-1 .
\]
For each pair run through $h\ge1$ with $h^4D<2^{62}$. Keep $z=h^4 C$ when $16\mid z$ and $h^4D$ is below the depth bound of Section 2 for the sum. This covers every possible $c$. The coefficient list and the successive ranges of $h$ are checked separately. The segment certificates check the required bits for each retained $z$ and the joins check coverage of the whole range. \reflean{EvenCore}{13}{141} \reflean{EvenGrid}{12}{144} \reflean{EvenCover}{11}{143}

Here is the finite assertion, with the order of the two odd terms chosen by their residues. For each
\[
 (r,r')=(15,1),(13,3),(7,9),(5,11)
\]
there is no coprime pair in $O_r(2^{62})\times O_{r'}(2^{62})$ with sum among the retained values. We give the details of the certificate because a sieve of the sums alone would leave a question about whether every pair was reached.

For a row $x$ and column $y$, write $x=16X+r$, $y=16Y+r'$. Then $(x+y)/16=X+Y+1$. For $J=65521$ and
\[
 M=Jp,\qquad p\in\{2,3,5,7,11,13,17,19,23,29\},
\]
store masks for $Y\bmod M$ and $z/16\bmod M$. A mask is a set of residues represented by its binary digits. Shift the second mask cyclically so that bit $i$ reads bit $i+X+1\bmod M$, intersect with the first mask, and project onto residues modulo $J$. Intersect these projections over $M$. Any genuine column retains bit $Y\bmod J$ throughout. In detail, projection combines a bit string with its right shift by $J,2J,4J,\ldots$ successively using bitwise union. After $k$ steps the bit at $i$ includes every original bit at $i+tJ$ for $0\le t<2^k$. The chosen $k$ satisfies $2^kJ\ge M$. \reflean{C62Proof}{8}{128} \reflean{C62Proof}{26}{129} \reflean{C62Proof}{96}{132}

A binary tree assigns each column to a leaf selected by $Y\bmod J$. At a split of width $w$, pass the low $w$ bits left and shift right by $w$ for the other child. The membership check follows the corresponding division of indices. A nonzero leaf tests all its columns. It excludes a coprime pair whenever the sum fails one of the twelve further masks on $z$ in the definition of \texttt{hit} \reflean{C62Masks}{30}{122}. These cover every retained $z$ by the grid check above. Thus no true pair can lie in a skipped branch or be discarded at a leaf. \reflean{C62Proof}{64}{131} \reflean{C62Proof}{117}{133}

The evaluations for the four residue pairs give no surviving coprime pair. The linked proofs include the row checks, the coverage of the column trees and the two possible orders. \reflean{C62Pair15}{10}{125} \reflean{C62Pair13}{11}{124} \reflean{C62Pair7}{12}{127} \reflean{C62Pair5}{13}{126} \reflean{C62Join}{12}{121} \reflean{C62Exclude}{9}{120}
These exhaust the odd residues summing to zero modulo $16$, proving the proposition. \reflean{C62Assemble}{11}{106}
\end{proof}

\section{Two odd squares}
Henceforth write $e+x=y$ with $e$ even and $x,y$ odd. The order of $e,x$ is unrestricted. We remove the most numerous square cases before treating the other types.

\subsection{A difference of fourth powers}
\begin{lemma}\label{pure}
If $0<B<C<2^{74}$ are coprime fourth powers, then $C-B$ is not fourth-full.
\end{lemma}
\begin{proof}
Write $C=s^4$, $B=t^4$. Then $s\le370727$ and
\[
 C-B=(s-t)(s+t)(s^2+t^2).
\]
An odd prime dividing two factors would divide both $s$ and $t$. For example, at $s\equiv\pm t$ the last factor reduces to $2t^2$. Consequently each factor must be fourth-full at odd primes. Also $4\nmid s^2+t^2$ by coprimality. \reflean{Split780}{36}{186} \reflean{Split780}{68}{187}

For $H>0$ put $D_H=\{z/16:z\in F(16H),\,16\mid z\}$. This contains all positive integers below $H$ fourth-full at odd primes. Enumerate
$u\in D_{370728}$ and $v\in D_{741455}$. Require $u<v$, $u+v\le741454$ and $u+v$ even. Recover $s=(v+u)/2$ and $t=(v-u)/2$ and require $(s,t)=1$. The odd part of $s^2+t^2$ must occur among the odd entries of $F(2^{38})$ since $2s^2<2^{38}$. The check tests its residues modulo $4093,8191,16381$ and then actual membership. It returns no pair. The range proof takes $u=s-t$, $v=s+t$. \reflean{PureCheck780}{53}{176} \reflean{PureCert780}{4}{171} \reflean{Pure780}{8}{169}
\end{proof}

\subsection{A directional inequality}
Suppose $y=u^2$ and $x=v^2$. Then $u>v>0$ are coprime odd powerful integers (every nonzero prime exponent is at least two). Put $S=u+v$, $D=u-v$. Thus $e=SD$ and $(S,D)=2$.
\begin{lemma}\label{direction}
If $\log S\ge9$, then
\[
 .3927\log D\le .3001\log S+1.493\log 2 .
\]
\end{lemma}
\begin{proof}
Apply \eqref{global} to the single ratio $-u/v$ with coordinates $-u,v$ and $R=\{-u/v,-v/u\}$. Its cost beyond $\log S$ is at most $\log2$, since $\log2+B(q)<0$. Write $b_p=\nu_p(S)$, $d_p=\nu_p(D)$. The local gain used is
\[
 .6999 b_p+.3927 d_p-.493\,\mathbf1_{p=2}.
\]
For odd $p\nmid SD$ the inactive estimate gives zero, since $u,v$ are coprime and their positive orders are at least two. At odd $p\mid SD$ just one order is positive and is at least four. The ratio differs from $1$ by $-S/v$ and from $-1$ by $-D/v$. The quotient estimate gives $J$ with derivative lower bound one below the positive order, since $v$ is a unit at that prime. The scaled short or long estimate at parameter $3/4$ gives the indicated slope. \reflean{DirectionFinite}{37}{157} \reflean{DirectionLocal}{107}{163}
At $2$ one order is one and the other is $m-1$ for $m=\nu_2(e)\ge4$. If $b_2=m-1$, the required gain is at most $G_s$ from Section 2, since $.6999(m-1)+.3927-.493\le G_s$. In the other order $.6999+.3927(m-1)-.493\le G_l$. The four columns verify both comparisons. \reflean{DirectionLocal}{72}{161} \reflean{DirectionLocal}{89}{162} \reflean{DirectionFinite}{64}{158}
Summing gives $.6999\log S+.3927\log D\le\log S+1.493\log2$, as claimed. \reflean{Directional}{27}{165} \reflean{RootCaps}{13}{178}
\end{proof}

\begin{lemma}\label{caps}
One has $u<2^{34}$ and $D<2^{31}$.
\end{lemma}
\begin{proof}
Suppose first $u\ge2^{34}$. If $S\le4D$, Lemma~\ref{direction} gives
$.0926\log S\le .3927\log4+1.493\log2$, contrary to $S\ge2^{34}$. Hence $4D<S$, so $S\ge3\cdot2^{33}$ since $2u=S+D$. Now
\[
 .3927\log20+1.493\log2<.0926\log(3\cdot2^{33})
\]
gives $20D<S$ by the same argument. Thus $19u\le21v$ and $9e\le2x$. It follows that $(\sqrt e+\sqrt y)^2\le(5/2)x$, for instance by expanding $(3\sqrt y-7\sqrt e)^2\ge0$. By \eqref{budget}, $W(x)<2^{78}$. Since $y\ge2^{68}$ and $y\le11x/9$, we have
\[
 \D(x)<49,\qquad \D(y)<8 .
\]
\reflean{RootCaps}{37}{179}

Both remainders are odd squares since the exponents of a square remain even modulo four. Thus $\D(y)=1$. For odd $n$, $\D(n)\equiv n\pmod{16}$ because the fourth power removed is $1$ modulo $16$. This is the divisor $16$ case of the congruence modulo $(e,240)$ used in the proof. As $16\mid e$, also $\D(x)\equiv1\pmod{16}$. Among positive odd squares below $49$ only $1$ qualifies. Lemma~\ref{pure} now gives a contradiction. \reflean{Gap780}{25}{168} \reflean{DeltaSquare780}{26}{152} \reflean{DeltaSquare780}{39}{153}

We have $S<2^{35}$. If $D\ge2^{31}$ the hypothesis of Lemma~\ref{direction} holds, but $.3927\cdot31>.3001\cdot35+1.493$. \reflean{RootCaps}{103}{180} \reflean{Roots780}{10}{181}
\end{proof}

\subsection{The finite check on half-sums}
\begin{proposition}\label{square}
The odd numbers $x,y$ cannot both be squares.
\end{proposition}
\begin{proof}
Of $S/2,D/2$ one is odd, say $t$, and the other, $f$, is divisible by $4$ since $16\mid SD$. They are coprime. Each is fourth-full at all odd primes since $e=4tf$ is fourth-full. Therefore $t$ belongs to the odd part of $F(2^{34})$ and
\[
 f\in\{z/4:z\in F(2^{36}),\ 16\mid z\}.
\]
Indeed $4f$ is fourth-full. Recover $u=t+f$ and $v=|t-f|$. Require $u<2^{34}$, $\min(t,f)<2^{30}$ and $(u,v)=1$. \reflean{SquareShape780}{86}{226} \reflean{SquareShape780}{101}{227}

Write $u=d w^2$ with $d$ squarefree. Since $u$ is powerful, $d\mid w$. Thus $u=d^3l^2$ and $\D(u^2)=d^2$, giving $ud^2<2^{37}$ by \eqref{three}. In particular $d^5<2^{37}$, so $d\le168$. Odd squares are $1$ modulo $8$ and $d^3\equiv d\pmod8$. It suffices to try the 21 integers $d=(u\bmod8)+8j$, $0\le j<21$, stopping when $ud^2\ge2^{37}$. \reflean{SquareShape780}{16}{223} \reflean{SquareCheck780}{92}{221}

For each pair the certificate requires $(uv,P)^2\mid uv$, with $P$ the squarefree product checked in \texttt{SqPrimeBools}. This follows prime by prime from the powerfulness of $u,v$. For at least one trial $d$ we also need $d^3\mid u$ and $u/d^3$ a square residue modulo each of
\[
 8,315,143,323,667,1147,41,43,47,53,59,61 .
\]
All square residues are covered by checking the bases modulo each modulus. Every pair fails at least one required test. The calculation joins 140 blocks of rows, with the input lists checked against the enumerations above. \reflean{SqPrime}{31}{200} \reflean{SquareCheck780}{52}{218} \reflean{SqProof}{5}{202} \reflean{SqJoin}{151}{194} \reflean{SqFinite}{5}{192} \reflean{SqClose}{9}{189}
\end{proof}

\section{Fourteen combinations of residue and type}
We now have $y=x+e$, $16\mid e$, $x,y$ odd and at least one of $x,y$ nonsquare. Let $s=0$ when $e<x$ and $s=1$ when $x<e$. Thus $x$ is respectively the larger or smaller summand. A \emph{hit} is a pair of positive integers $x,y$ with $(x,y)=1$ in the indicated order, $y=x+16d$, $d>0$, and $16d<2^{74}$ fourth-full. The lists on which we test hits already impose the conditions on $x,y$. \reflean{ab/Direct780}{11}{326}

\subsection{The three lists}
Define lists $V_{\lambda,r,t}$ indexed by a position $\lambda$, an odd residue $r$ modulo $16$ and a type $t$. The two strict bounds on the entry $n$ and its weight are as follows.
\begin{center}
\begin{tabular}{clcc}
\toprule
$\lambda$&Role&$n<$&$W(n)<$\\
\midrule
0&smaller summand&$2^{73}$&$2^{222}$\\
1&larger summand&$2^{74}$&$2^{91}$\\
2&sum&$2^{74}$&$2^{74}$\\
\bottomrule
\end{tabular}
\end{center}
The first weight bound follows already from $W(n)\le n^3$. The other bounds are \eqref{three}. \reflean{Direct74}{42}{229}
Use $C=i^5j^6k^7$ and $K=ij^2k^3$ from Lemma~\ref{coordinates}. For the indicated limits $H,B$ and for odd $i,j,k$ with $C\equiv r\pmod{16}$ enumerate $n=h^4C$ with $h$ positive odd and
\[
 h^4\le\min\left(\left\lfloor\frac{H-1}C\right\rfloor,
                     \left\lfloor\frac{B-1}{CK^2}\right\rfloor\right).
\]
The formal lists allow a relaxation of squarefreeness. With $P$ the fixed product in \texttt{Rows74}, retain $z=ijk$ if $(z/(z,P),P)=1$. Every squarefree $z$ passes. Extra representations can only enlarge the work. The type is $0$ when $i=j=k=1$, $1$ when $i=k=1$ and $j>1$, and $2$ otherwise. Types $0,1$ are squares, with type $0$ a fourth power. This implication is all that is needed for the relaxed lists. \reflean{Rows74}{10}{235} \reflean{Rows74}{51}{237}

The list identities are part of the certificate. For a coefficient $C$ with fourth-power limit $L$, a cursor keeps the next odd $h$, the remaining step count and $(C,L)$. Reading it emits $h^4 C$ and advances by two if $h^4\le L$. The invariant is that the unconsumed list equals the remaining part of this progression followed by the expansions of the untouched coefficients. Trimming an exhausted cursor preserves this invariant. Induction over the chunks proves that their concatenation is the desired list, including the last element of each progression. \reflean{Stream74}{42}{241} \reflean{Stream74}{84}{243} \reflean{Stream74}{117}{245} \reflean{Rows74}{122}{239}

\subsection{Which pairs of lists must be checked?}
An odd fourth power has residue $1$ and an odd sixth power has residue $1$ or $9$ modulo $16$. Thus type $0$ requires $r=1$ and type $1$ requires $r\in\{1,9\}$. Since $x\equiv y\pmod{16}$ and Proposition~\ref{square} rules out two square types, at least one type must be $2$. The following table is exhaustive. Its last column names the check in Sections 6 and 7. \reflean{ab/Empty780}{14}{249} \reflean{Labels74}{12}{231}
\begin{center}
\begin{tabular}{cll}
\toprule
$r$ & $(t,u)$ for the odd summand and sum & Method\\
\midrule
1 & $(0,2)$ & reflected\\
1 & $(1,2),(2,1),(2,2)$ & blocks\\
1 & $(2,0)$ & forward and large tail\\
3,5,7 & $(2,2)$ & reflected\\
9 & $(1,2),(2,1)$ & reflected\\
9 & $(2,2)$ & blocks\\
11,13 & $(2,2)$ & reflected\\
15 & $(2,2)$ & packed blocks\\
\bottomrule
\end{tabular}
\end{center}
This gives $5+3+3+2+1=14$ triples $(r,t,u)$. The exact obligation for each is
\begin{equation}\label{pending}
 \text{no hit in } V_{1-s,r,t}\times V_{2,r,u}\qquad(s=0,1).
\end{equation}
Indeed the two positions correspond to $x$ and $y$ respectively. A genuine solution has $(x,y)=1$ since $(x,e)=1$. Taking $d=e/16$ constructs a hit. \reflean{Labels74}{22}{232} \reflean{Direct74}{16}{228}

\section{Certificates for odd sums}
\subsection{The common test at a leaf}
\begin{lemma}\label{strip}
Let $0<n<2^{74}$ be fourth-full. Write $P=\prod_{p\le300}p$ over primes, $g=(n,P)$ and $w=n/(n,g^{74})$. Then $g^4\mid n$ and $w$ is a $j$th power for some $j\in\{4,5,6,7\}$.
\end{lemma}
\begin{proof}
The first assertion follows from squarefreeness of $P$. All prime orders in $n$ are below $74$, so the quotient strips exactly the primes at most $300$. It is still fourth-full. In the decomposition $w=h^4 i^5 j_0^6 k^7$ any base greater than one is at least $301$. Two such bases would give $w\ge301^9>2^{74}$. With at most one such base the result follows, including $w=1$. \reflean{ab/Strip780}{28}{355} \reflean{ab/Strip780}{45}{356} \reflean{ab/Strip780}{115}{358}
\end{proof}
The predicate $\mathcal P(n)$ checks the divisibility and power conditions of Lemma~\ref{strip}. For each exponent, first test residues using masks checked on all bases modulo the following integers.
\[
\begin{array}{c|llll}
 j&4&5&6&7\\ \hline
 \text{moduli}&1040,493&341,41,61&504,247&1247,71,113.
\end{array}
\]
For a surviving exponent, bisect $[0,2^{19})$ for 19 steps, comparing powers with $w$ and testing equality at the final lower endpoint. A genuine root starts in the interval and remains there by monotonicity. Thus every hit has $\mathcal P(y-x)$ true. \reflean{ab/FastCheck780}{12}{328} \reflean{ab/FastCheck780}{24}{329} \reflean{ab/FastCheck780}{118}{345}
The lists of numerical constants used by the block test have the same mathematical predicate. \reflean{Batch}{8}{271}

\subsection{Blocks and the residue 15 calculation}
For each of $(1,1,2),(1,2,1),(1,2,2),(9,2,2)$ use both orders. Group $y$ by $L\le y<H$ and $(y,m)=g$. Coverage means that each $y$ is in at least one such block. A common upper cutoff for the $y$ list also bounds every relevant $x$ because $x<y$. For a hit in this block $(x,g)=1$ and
\[
 \begin{cases}
 x<H,\ L<2x,&s=0,\\
 2x<H,&s=1.
 \end{cases}
\]
These follow respectively from $x<y<2x$ and $2x<y$. Compare the supplied lists against the filtered inputs, then check every pair of each block in the required order for coprimality and $\mathcal P(y-x)$. Every block passes the exclusion. \reflean{Batch}{12}{272}
For example, the two end checks for $(1,1,2)$ join the individual blocks with the source-list equalities. \reflean{Job0R1T1U2End}{12}{282} \reflean{Job1R1T1U2End}{23}{286}

For $(15,2,2)$ the gcd is taken with $15$. Numbers in the packed pieces are read in base $2^{67}$, low digit first. The coverage tests bound the $y$ values by $y<2^{67}$. In the second order it suffices to keep $x<2^{66}$, since $2x<y$. The checks compare the decoded lists with the selected values, thus also detecting any missing digit that changes a list. Each leaf again tests the corresponding order, gcd and $\mathcal P$. \reflean{LeftCore15}{33}{308} \reflean{LeftEnd15}{23}{309} \reflean{ab/Link15}{49}{347} \reflean{ab/Assemble15}{225}{321}

\subsection{A shared table for even differences}
The remaining nine labels use projections of the possible differences. Put $J=370759$. For every positive fourth-full $e$ divisible by $16$ with $e<2^{73}$, the table contains the residue of $e/16$ modulo each
\[
 M=Jp,\qquad p=5,7,11,13,17,19,23,29,31,37,41,43 .
\]
To see how these entries are certified, write $e=h^4C$ as in Section 5. If $16\mid C$ then $e/16=(C/16)h^4$. Otherwise $C$ is odd by its form, $h$ is even, and $e/16=C(h/2)^4$. The grid therefore needs progressions $d a^4$ only. For each coefficient $d$ it checks an endpoint $K$ with $16d(K+1)^4\ge2^{73}$. Any relevant $a$ lies in $1\le a\le K$. The grid verifies representation of the coefficients, then the modular checks verify the bits of these progressions over all their pieces. \reflean{L0Grid}{62}{300} \reflean{L0Shapes}{63}{307} \reflean{L0Link}{7}{305} \reflean{L0Audit}{10}{290} \reflean{L0Ready}{19}{306}

For a difference $y-x=16d$ we have $\lfloor y/16\rfloor=\lfloor x/16\rfloor+d$. Write $A,B$ for these row and column quotients respectively, so that $B=A+d$. Modulo $M$ intersect the column mask with the mask whose bit at $i$ is the difference bit at $i-A\bmod M$. Project the result modulo $J$ as in Section 3. The column bit $B\bmod J$ survives every projection. The only numerical conditions needed for this projection are $J\mid M$, $M>0$ and $M\le2^kJ$ for the chosen number $k$ of folds. \reflean{ab/Diff780}{58}{323} \reflean{ab/Diff780}{111}{325}
The column proof also locates the actual number at its indexed leaf. At a nonempty leaf the test excludes $x<y$, $16\mid y-x$, $(x,y)=1$ and $\mathcal P(y-x)$ holding together. A collision between residues may cause extra comparisons but cannot delete a pair. \reflean{Sound}{7}{317} \reflean{Sound}{53}{319} \reflean{Sound}{60}{320}

\subsection{Two directions of the table}
For the eight reflected labels in the table of Section 5, the certificate bounds every sum by $y<m$ for a label-specific $m\le2^{73}$. Hence $x<y<m$ and $e<2^{73}$. The smaller-position list $V_{0,r,t}$ contains all relevant $x$ from either order: the height is now below $2^{73}$ and the weight bound for position zero is weaker. \reflean{Union74}{18}{247}
Use the row $2^{74}-y$ and the column $2^{74}-x$. The difference is unchanged, the quotient identity still holds, and the leaf test restores the order $x,y$. This proves both orders together. \reflean{Bridges}{13}{273}
The eight terminating checks are
\reflean{B1T0U2Clear}{10}{267} \reflean{C3T2U2Clear}{10}{275} \reflean{B5T2U2Clear}{10}{268} \reflean{A7T2U2Clear}{10}{252} \reflean{A9T1U2Clear}{10}{253} \reflean{C9T2U1Clear}{10}{276} \reflean{A11T2U2Clear}{10}{250} \reflean{A13T2U2Clear}{10}{251}.

For $(1,2,0)$ the sum $y$ is a fourth power. Use $x$ as row and $y$ as column. For $x<2^{73}$ the same inclusion in position zero applies. For $x\ge2^{73}$ only $s=0$ is possible and the additional high rows of position one are checked. This settles $e<2^{73}$. The forward proof takes the large-difference argument below as its second input. \reflean{Bridges}{33}{274}

\section{The upper interval for a fourth-power sum}
\begin{proposition}\label{tail}
For $(1,2,0)$ there is no hit with $e\ge2^{73}$.
\end{proposition}
\begin{proof}
Since $y<2^{74}$ we must have $x<e$, so $s=1$. The source lists consist of fourth-full numbers, and type zero gives $y=t^4$. \reflean{Heavy74}{10}{360}
If $x\le2^{72}$ then $2x\le e$ and the last estimate of Section 2 yields $W(e)<2^{72}$, which is impossible. Hence
\begin{equation}\label{tailbounds}
 2^{72}<x<2^{73},\qquad 3\cdot2^{72}<t^4<2^{74}.
\end{equation}
By Lemma~\ref{pure}, $\D(e)\ne1$. The even bound $W(e)<2^{79}$ gives $\D(e)<8$. If $\D(e)$ is even, then $\nu_2(e)\ge5$ because $16\mid e$ and $\nu_2(e)$ is nonzero modulo four. Now $W(e)<2^{76}$ gives $\D(e)<3$. Thus
\[
 t^4=x+k v^4,\qquad k=\D(e)\in\{2,3,5,7\}.
\]
\reflean{LargeTail}{15}{361}

The filtered source row covers the $x$ in \eqref{tailbounds}. Every possible odd $t$ occurs in
\[
 t=345001+2i,\qquad 0\le i<16384,
\]
since $345000^4\le3\cdot2^{72}$ and $370728^4\ge2^{74}$. The extra indices at the upper end are harmless. \reflean{TailSource}{15}{372}
For each $k$, start with all $16384$ bits. For an auxiliary modulus $p>1$ verify that $2$ has inverse $b$ modulo $p$. For every pair of residues $j,v$ put $Y=(2j)^4$ and $X=Y-kv^4$ modulo $p$. Require bit $j$ in row $X$ except when $X=Y=0$, which would contradict coprimality. A true solution has $j\equiv i+345001b\pmod p$. Periodic extension and shifting the starting point place the allowed bits at their indices $i$. The check on the repeated length covers the window even after the shift. Intersection retains every genuine solution. \reflean{Tile}{58}{374} \reflean{Search}{14}{363}
Bisect the bit interval fourteen times, skipping empty halves. At a surviving index test $x<t^4-x$, $t^4<2^{74}$, $(x,t^4)=1$, $k\mid t^4-x$ and the fourth-power test for $(t^4-x)/k$. Each is necessary. \reflean{Sparse}{13}{365} \reflean{Search}{36}{364}
All four checks exclude their respective cases. \reflean{Tail2}{29}{366} \reflean{Tail3}{29}{367} \reflean{Tail5}{29}{368} \reflean{Tail7}{29}{369}
This proves the proposition. \reflean{TailCore}{14}{370} \reflean{LargeTail}{67}{362}
\end{proof}

\section{Conclusion and checks}
\begin{proof}[Proof of Theorem~\ref{main}]
The upper interval closes the forward calculation. \reflean{ForwardClear74}{12}{281}
The block, reflected and forward certificates prove \eqref{pending} for all fourteen labels in both orders. \reflean{Exclusion780}{27}{375} \reflean{Labels74}{25}{233}
In \eqref{triple}, Proposition~\ref{even} excludes even $c$. For odd $c$, Proposition~\ref{square} removes two odd squares. Section 5 would then produce a hit, contrary to \eqref{pending}. This proves the obstruction. \reflean{Direct74}{52}{230} \reflean{Exclusion780}{44}{376}
By the two-element reduction, $\mathcal S_4$ is empty. Section 1 supplies all the positive cases, and its $r=6$ case disproves universal finiteness. \reflean{Statement780}{13}{22} \reflean{Classification780}{46}{5}
Finally $r$-fullness implies fourth-fullness for $r\ge4$. Unequal summands can be ordered. Equal coprime summands must both be $1$, whose sum $2$ is not fourth-full. \reflean{Classification780}{12}{2} \reflean{Original}{8}{16} \reflean{Original}{16}{17}
\end{proof}

\subsection{An independent integer enumeration}
Table~\ref{counts} records a separate check of the finite domains. It uses the unique representation of Lemma~\ref{coordinates}, with squarefreeness imposed in full. Its counts refer to this enumeration only. In particular they do not measure the number of kernel reductions, packed entries or modular survivors in the formal proof.

Enumerate all even fourth-full integers below $2^{74}$ and sort the resulting $2\,361\,828$ entries. For the even-sum case take the four residue pairs and require $x+y<2^{62}$. Test the sum by membership in the sorted list. For the square case take all odd fourth-full squares $x<2^{73}$ and $y<2^{68}$ with $W(y)<2^{74}$ and a common residue modulo $16$. For the remaining cases use Section 5, with the canonical type and bounds for each position. In both odd-sum calculations test the difference $y-x$ by membership, using $y/2<x<y$ for $s=0$ and $2x<y$ for $s=1$. Count coprime pairs only after exact membership. The square check drops the weight bound on $x$ when $x$ is the larger summand. This only enlarges its search.

\begin{table}[ht]
\centering\small
\caption{Independent counts before and after exact membership. In the last column the gcd must also be one.}\label{counts}
\begin{tabular}{lrrr}\toprule
Domain & Pairs & Fourth-full even term & Coprime\\\midrule
Even sum & 393,050,321&79,309&0\\
Odd squares & 2,710,507,937&23,646&0\\
Fourteen labels &3,967,566,906&89,015&0\\\midrule
Total &7,071,125,164&191,970&0\\\bottomrule
\end{tabular}
\end{table}
The accompanying \texttt{recount.cpp} uses unsigned 128-bit integers for the values. Bounds on a weight are tested by division before multiplication. Two preliminary bit lookups use the same keys on insertion and query. Their collisions can only increase the number of binary searches. The computation reads no Lean tables. The formal proof above uses none of these counts.

\begin{center}
\small
\begin{tabular}{@{}rrr rrrr@{}}
\toprule
&&&\multicolumn{2}{c}{Pairs before membership}&\multicolumn{2}{c}{After membership}\\
\cmidrule(lr){4-5}\cmidrule(l){6-7}
$r$&$t$&$u$&$s=0$&$s=1$&$s=0$&$s=1$\\\midrule
1&0&2&6,460,750&34,146,473&282&2,636\\
1&1&2&908,040&5,529,809&372&964\\
1&2&0&247,603,423&2,490,075,040&4,088&10,968\\
1&2&1&500,624&2,685,166&273&751\\
1&2&2&894,471&5,229,954&328&1,164\\
3&2&2&101,374,780&640,204,102&4,583&15,065\\
5&2&2&23,648,470&149,716,032&2,906&10,555\\
7&2&2&11,011,264&67,878,313&3,401&5,310\\
9&1&2&718,467&3,897,281&312&1,260\\
9&2&1&7,599,013&50,992,122&1,283&2,642\\
9&2&2&218,314&1,164,140&170&508\\
11&2&2&11,145,420&64,070,522&1,932&6,756\\
13&2&2&3,821,173&22,284,367&1,318&4,175\\
15&2&2&1,997,128&11,792,248&1,143&3,870\\
\bottomrule
\end{tabular}
\end{center}
These are the fourteen contributions to the third row of Table~\ref{counts}. The separate order counts also check the strict split at $2x=y$. Equality there is impossible since $x$ is odd and $e$ even.
\subsection{Scope and attribution}
This is a second presentation of the classification in \cite{first}, with a different proof of the finite exclusion and a different split in the binomial construction. The original note's quantitative extension and its separate computation receive no formal verification here. The kernel checks the formal declarations, while the mathematical exposition and its correspondence with the question remain open to review.

Xiru An directed the project and submits the problem-specific development. OpenAI Codex assisted extensively with the mathematics, Lean code, computation, checking and writing. OpenAI supplied the underlying spectral work and the earlier mathematical exclusion. The example for $r=5$ is due to Stijn Cambie. The problem discussion credits GPT-5.5 Pro prompted by Liam Price for the binomial construction. We follow Eonwoo Yoo's formal proof for $r\ge6$. The \href{\repo/blob/\pin/NOTICE.md}{source record} gives the origins and licenses of the reused files. No independent human review is claimed.

\clearpage\appendix
\section{Declaration index}
The entries below link to the proof revision \cite{formal}. The left column gives the citation used in the text. A name is local to the indicated file, including private lemmas. The accompanying \texttt{Correspondence.md} gives qualified names and links to the full inventory of the numerical blocks and data definitions. The index follows dependencies of the eight public results, stopping at the imported libraries. For example, the weighted proof uses \texttt{global74} directly. The separately proved \texttt{height780} is not a premise of the obstruction.
\small\renewcommand{\arraystretch}{1.10}
\begin{longtable}{@{}rll@{}}
\toprule
Ref.&Module&Declaration\\\midrule\endhead
\bottomrule\endfoot
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 1. Classification and positive cases}\\*
L1&\texttt{Classification780}&\href{\repo/blob/\pin/Classification780.lean\#L9}{\texttt{fullMono780}}\\
L2&\texttt{Classification780}&\href{\repo/blob/\pin/Classification780.lean\#L12}{\texttt{noPair780}}\\
L3&\texttt{Classification780}&\href{\repo/blob/\pin/Classification780.lean\#L29}{\texttt{classification780}}\\
L4&\texttt{Classification780}&\href{\repo/blob/\pin/Classification780.lean\#L42}{\texttt{answer780}}\\
L5&\texttt{Classification780}&\href{\repo/blob/\pin/Classification780.lean\#L46}{\texttt{not\_all\_finite780}}\\
L6&\texttt{Erdos939PowerfulSums.Binomial}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Binomial.lean\#L11}{\texttt{cardOdds}}\\
L7&\texttt{Erdos939PowerfulSums.Binomial}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Binomial.lean\#L18}{\texttt{binomial}}\\
L8&\texttt{Erdos939PowerfulSums.Binomial}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Binomial.lean\#L30}{\texttt{digitLess}}\\
L9&\texttt{Erdos939PowerfulSums.Binomial}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Binomial.lean\#L37}{\texttt{witness}}\\
L10&\texttt{Erdos939PowerfulSums.Binomial}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Binomial.lean\#L184}{\texttt{abundantSums}}\\
L11&\texttt{Erdos939PowerfulSums.Defs}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Defs.lean\#L23}{\texttt{Erdos939Sums}}\\
L12&\texttt{Erdos939PowerfulSums.Powerful}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Powerful.lean\#L8}{\texttt{fullScaled}}\\
L13&\texttt{Erdos939PowerfulSums.Powerful}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Powerful.lean\#L15}{\texttt{fullPow}}\\
L14&\texttt{Erdos939PowerfulSums.Powerful}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Powerful.lean\#L18}{\texttt{fullMul}}\\
L15&\texttt{Erdos939PowerfulSums.Powerful}&\href{\repo/blob/\pin/Erdos939PowerfulSums/Powerful.lean\#L26}{\texttt{coprimeFinset}}\\
L16&\texttt{Original}&\href{\repo/blob/\pin/Original.lean\#L8}{\texttt{main\_negative}}\\
L17&\texttt{Original}&\href{\repo/blob/\pin/Original.lean\#L16}{\texttt{no\_sum}}\\
L18&\texttt{Reduction}&\href{\repo/blob/\pin/Reduction.lean\#L6}{\texttt{five}}\\
L19&\texttt{Reduction}&\href{\repo/blob/\pin/Reduction.lean\#L33}{\texttt{pair}}\\
L20&\texttt{Statement780}&\href{\repo/blob/\pin/Statement780.lean\#L7}{\texttt{erdos\_939}}\\
L21&\texttt{Statement780}&\href{\repo/blob/\pin/Statement780.lean\#L10}{\texttt{noFourFullTriple}}\\
L22&\texttt{Statement780}&\href{\repo/blob/\pin/Statement780.lean\#L13}{\texttt{existenceClassification}}\\
L23&\texttt{Statement780}&\href{\repo/blob/\pin/Statement780.lean\#L17}{\texttt{noPrimitivePair}}\\
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 2. Weighted height estimates}\\*
L24&\texttt{Apply}&\href{\repo/blob/\pin/Apply.lean\#L9}{\texttt{delta780\_bonus}}\\
L25&\texttt{Apply}&\href{\repo/blob/\pin/Apply.lean\#L14}{\texttt{orient}}\\
L26&\texttt{Apply}&\href{\repo/blob/\pin/Apply.lean\#L19}{\texttt{weighted\_bound}}\\
L27&\texttt{Bands}&\href{\repo/blob/\pin/Bands.lean\#L20}{\texttt{makeBand}}\\
L28&\texttt{Bands}&\href{\repo/blob/\pin/Bands.lean\#L47}{\texttt{band2}}\\
L29&\texttt{Bridge780}&\href{\repo/blob/\pin/Bridge780.lean\#L9}{\texttt{toValuation}}\\
L30&\texttt{Delta780}&\href{\repo/blob/\pin/Delta780.lean\#L10}{\texttt{delta780\_spec}}\\
L31&\texttt{Delta780}&\href{\repo/blob/\pin/Delta780.lean\#L13}{\texttt{delta780\_pos}}\\
L32&\texttt{Delta780}&\href{\repo/blob/\pin/Delta780.lean\#L19}{\texttt{delta780\_factorization}}\\
L33&\texttt{Delta780}&\href{\repo/blob/\pin/Delta780.lean\#L27}{\texttt{delta780\_small}}\\
L34&\texttt{Delta780}&\href{\repo/blob/\pin/Delta780.lean\#L32}{\texttt{delta780\_unique}}\\
L35&\texttt{Delta780}&\href{\repo/blob/\pin/Delta780.lean\#L45}{\texttt{delta780\_of\_split}}\\
L36&\texttt{Delta780}&\href{\repo/blob/\pin/Delta780.lean\#L62}{\texttt{full4\_decompose\_delta}}\\
L37&\texttt{Even780}&\href{\repo/blob/\pin/Even780.lean\#L19}{\texttt{gain780}}\\
L38&\texttt{Even780}&\href{\repo/blob/\pin/Even780.lean\#L34}{\texttt{orientEven}}\\
L39&\texttt{Even780}&\href{\repo/blob/\pin/Even780.lean\#L39}{\texttt{even\_c780}}\\
L40&\texttt{Even780}&\href{\repo/blob/\pin/Even780.lean\#L62}{\texttt{even\_b780}}\\
L41&\texttt{Even780}&\href{\repo/blob/\pin/Even780.lean\#L85}{\texttt{even\_band780}}\\
L42&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L13}{\texttt{splitPrime780}}\\
L43&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L30}{\texttt{splitProd780}}\\
L44&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L46}{\texttt{full4\_decompose}}\\
L45&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L73}{\texttt{rootsAux780\_complete}}\\
L46&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L92}{\texttt{roots780\_complete}}\\
L47&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L105}{\texttt{squarefree780\_complete}}\\
L48&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L134}{\texttt{mem\_coefficients780}}\\
L49&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L145}{\texttt{mem\_enumerate4With}}\\
L50&\texttt{Generate780}&\href{\repo/blob/\pin/Generate780.lean\#L155}{\texttt{mem\_enumerate4}}\\
L51&\texttt{Global74}&\href{\repo/blob/\pin/Global74.lean\#L5}{\texttt{global74}}\\
L52&\texttt{Ratio}&\href{\repo/blob/\pin/Ratio.lean\#L16}{\texttt{weighted\_ratio}}\\
L53&\texttt{Ratio}&\href{\repo/blob/\pin/Ratio.lean\#L50}{\texttt{weighted\_middle}}\\
L54&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L20}{\texttt{sum\_loss\_wild}}\\
L55&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L34}{\texttt{OK.inv}}\\
L56&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L38}{\texttt{Family.avoidsWild}}\\
L57&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L49}{\texttt{envelope}}\\
L58&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L85}{\texttt{arch\_pow}}\\
L59&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L98}{\texttt{roots}}\\
L60&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L112}{\texttt{localPair}}\\
L61&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L137}{\texttt{boundFlex}}\\
L62&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L186}{\texttt{$\nu$\_nonneg}}\\
L63&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L189}{\texttt{$\nu$\_order}}\\
L64&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L195}{\texttt{$\nu$\_min}}\\
L65&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L203}{\texttt{pays\_int}}\\
L66&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L216}{\texttt{signed}}\\
L67&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L233}{\texttt{v5}}\\
L68&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L236}{\texttt{v6}}\\
L69&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L239}{\texttt{v7}}\\
L70&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L242}{\texttt{chooseSlope}}\\
L71&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L272}{\texttt{weighted\_even}}\\
L72&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L323}{\texttt{weighted\_ratio\_even}}\\
L73&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L357}{\texttt{weighted\_middle\_even}}\\
L74&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L369}{\texttt{weighted\_c\_even}}\\
L75&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L379}{\texttt{weighted\_middle\_even5}}\\
L76&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L391}{\texttt{weighted\_c\_even5}}\\
L77&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L401}{\texttt{weighted\_middle\_even6}}\\
L78&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L413}{\texttt{weighted\_c\_even6}}\\
L79&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L423}{\texttt{weighted\_middle\_even7}}\\
L80&\texttt{Strong}&\href{\repo/blob/\pin/Strong.lean\#L435}{\texttt{weighted\_c\_even7}}\\
L81&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L20}{\texttt{sum\_loss\_flex}}\\
L82&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L34}{\texttt{OK.inv}}\\
L83&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L38}{\texttt{Family.avoidsFlex}}\\
L84&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L49}{\texttt{envelope}}\\
L85&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L85}{\texttt{arch\_pow}}\\
L86&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L98}{\texttt{roots}}\\
L87&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L105}{\texttt{localPair}}\\
L88&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L129}{\texttt{boundFlex}}\\
L89&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L179}{\texttt{$\nu$\_nonneg}}\\
L90&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L182}{\texttt{$\nu$\_order}}\\
L91&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L188}{\texttt{$\nu$\_min}}\\
L92&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L196}{\texttt{pays\_int}}\\
L93&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L209}{\texttt{signed}}\\
L94&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L232}{\texttt{bonus\_of\_cofactor}}\\
L95&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L248}{\texttt{Bonus.sq\_le}}\\
L96&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L260}{\texttt{v5}}\\
L97&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L263}{\texttt{v6}}\\
L98&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L266}{\texttt{v7}}\\
L99&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L269}{\texttt{chooseSlope}}\\
L100&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L299}{\texttt{weighted}}\\
L101&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L333}{\texttt{bitlog}}\\
L102&\texttt{Weighted}&\href{\repo/blob/\pin/Weighted.lean\#L338}{\texttt{weighted\_c\_lt}}\\
L103&\texttt{WildLocal}&\href{\repo/blob/\pin/WildLocal.lean\#L13}{\texttt{active\_short}}\\
L104&\texttt{WildLocal}&\href{\repo/blob/\pin/WildLocal.lean\#L40}{\texttt{active\_long}}\\
L105&\texttt{WildLocal}&\href{\repo/blob/\pin/WildLocal.lean\#L72}{\texttt{wild\_pair}}\\
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 3. Even sums}\\*
L106&\texttt{C62Assemble}&\href{\repo/blob/\pin/C62Assemble.lean\#L11}{\texttt{no\_even\_sum}}\\
L107&\texttt{C62Boost}&\href{\repo/blob/\pin/C62Boost.lean\#L30}{\texttt{run\_append}}\\
L108&\texttt{C62Boost}&\href{\repo/blob/\pin/C62Boost.lean\#L36}{\texttt{joined}}\\
L109&\texttt{C62Boost}&\href{\repo/blob/\pin/C62Boost.lean\#L43}{\texttt{firstRows}}\\
L110&\texttt{C62Boost}&\href{\repo/blob/\pin/C62Boost.lean\#L46}{\texttt{run\_cons}}\\
L111&\texttt{C62Boost}&\href{\repo/blob/\pin/C62Boost.lean\#L52}{\texttt{valid\_cons}}\\
L112&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L6}{\texttt{co1}}\\
L113&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L9}{\texttt{co3}}\\
L114&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L12}{\texttt{co5}}\\
L115&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L15}{\texttt{co7}}\\
L116&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L18}{\texttt{co9}}\\
L117&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L21}{\texttt{co11}}\\
L118&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L24}{\texttt{co13}}\\
L119&\texttt{C62Coeff}&\href{\repo/blob/\pin/C62Coeff.lean\#L27}{\texttt{co15}}\\
L120&\texttt{C62Exclude}&\href{\repo/blob/\pin/C62Exclude.lean\#L9}{\texttt{exclude}}\\
L121&\texttt{C62Join}&\href{\repo/blob/\pin/C62Join.lean\#L12}{\texttt{join\_pairs}}\\
L122&\texttt{C62Masks}&\href{\repo/blob/\pin/C62Masks.lean\#L30}{\texttt{hit}}\\
L123&\texttt{C62OddCover}&\href{\repo/blob/\pin/C62OddCover.lean\#L12}{\texttt{odds\_cover}}\\
L124&\texttt{C62Pair13}&\href{\repo/blob/\pin/C62Pair13.lean\#L11}{\texttt{coverX13}}\\
L125&\texttt{C62Pair15}&\href{\repo/blob/\pin/C62Pair15.lean\#L10}{\texttt{coverX15}}\\
L126&\texttt{C62Pair5}&\href{\repo/blob/\pin/C62Pair5.lean\#L13}{\texttt{coverX5}}\\
L127&\texttt{C62Pair7}&\href{\repo/blob/\pin/C62Pair7.lean\#L12}{\texttt{coverX7}}\\
L128&\texttt{C62Proof}&\href{\repo/blob/\pin/C62Proof.lean\#L8}{\texttt{fold\_bit}}\\
L129&\texttt{C62Proof}&\href{\repo/blob/\pin/C62Proof.lean\#L26}{\texttt{project\_bit}}\\
L130&\texttt{C62Proof}&\href{\repo/blob/\pin/C62Proof.lean\#L50}{\texttt{check\_final}}\\
L131&\texttt{C62Proof}&\href{\repo/blob/\pin/C62Proof.lean\#L64}{\texttt{check\_probe}}\\
L132&\texttt{C62Proof}&\href{\repo/blob/\pin/C62Proof.lean\#L96}{\texttt{sig\_live}}\\
L133&\texttt{C62Proof}&\href{\repo/blob/\pin/C62Proof.lean\#L117}{\texttt{apply\_pair}}\\
L134&\texttt{CertStep}&\href{\repo/blob/\pin/CertStep.lean\#L24}{\texttt{seg\_good}}\\
L135&\texttt{CertStep}&\href{\repo/blob/\pin/CertStep.lean\#L40}{\texttt{combine}}\\
L136&\texttt{CertStep}&\href{\repo/blob/\pin/CertStep.lean\#L50}{\texttt{complete\_seg}}\\
L137&\texttt{CertStep}&\href{\repo/blob/\pin/CertStep.lean\#L66}{\texttt{grid\_ok}}\\
L138&\texttt{CertStep}&\href{\repo/blob/\pin/CertStep.lean\#L72}{\texttt{app\_cert}}\\
L139&\texttt{CertStep}&\href{\repo/blob/\pin/CertStep.lean\#L78}{\texttt{one\_cert}}\\
L140&\texttt{EvenCore}&\href{\repo/blob/\pin/EvenCore.lean\#L8}{\texttt{depth\_eq}}\\
L141&\texttt{EvenCore}&\href{\repo/blob/\pin/EvenCore.lean\#L13}{\texttt{via\_grid}}\\
L142&\texttt{EvenCover}&\href{\repo/blob/\pin/EvenCover.lean\#L8}{\texttt{same\_pairs}}\\
L143&\texttt{EvenCover}&\href{\repo/blob/\pin/EvenCover.lean\#L11}{\texttt{even\_cover}}\\
L144&\texttt{EvenGrid}&\href{\repo/blob/\pin/EvenGrid.lean\#L12}{\texttt{checked62}}\\
L145&\texttt{Shape62}&\href{\repo/blob/\pin/Shape62.lean\#L11}{\texttt{mem\_roots}}\\
L146&\texttt{Shape62}&\href{\repo/blob/\pin/Shape62.lean\#L34}{\texttt{sq\_ok}}\\
L147&\texttt{Shape62}&\href{\repo/blob/\pin/Shape62.lean\#L57}{\texttt{fourth\_one}}\\
L148&\texttt{Shape62}&\href{\repo/blob/\pin/Shape62.lean\#L62}{\texttt{odd\_shape}}\\
L149&\texttt{WeightedGen780}&\href{\repo/blob/\pin/WeightedGen780.lean\#L20}{\texttt{mem\_weightedCoefficients780}}\\
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 4. Odd squares and fourth powers}\\*
L150&\texttt{DeltaSquare780}&\href{\repo/blob/\pin/DeltaSquare780.lean\#L6}{\texttt{delta780\_of\_square}}\\
L151&\texttt{DeltaSquare780}&\href{\repo/blob/\pin/DeltaSquare780.lean\#L23}{\texttt{delta780\_odd}}\\
L152&\texttt{DeltaSquare780}&\href{\repo/blob/\pin/DeltaSquare780.lean\#L26}{\texttt{delta780\_square\_one}}\\
L153&\texttt{DeltaSquare780}&\href{\repo/blob/\pin/DeltaSquare780.lean\#L39}{\texttt{delta780\_square\_gap}}\\
L154&\texttt{DirectionFinite}&\href{\repo/blob/\pin/DirectionFinite.lean\#L13}{\texttt{exact0}}\\
L155&\texttt{DirectionFinite}&\href{\repo/blob/\pin/DirectionFinite.lean\#L18}{\texttt{sep}}\\
L156&\texttt{DirectionFinite}&\href{\repo/blob/\pin/DirectionFinite.lean\#L29}{\texttt{min0}}\\
L157&\texttt{DirectionFinite}&\href{\repo/blob/\pin/DirectionFinite.lean\#L37}{\texttt{inactive\_dir}}\\
L158&\texttt{DirectionFinite}&\href{\repo/blob/\pin/DirectionFinite.lean\#L64}{\texttt{dir\_finite}}\\
L159&\texttt{DirectionLocal}&\href{\repo/blob/\pin/DirectionLocal.lean\#L13}{\texttt{active\_short}}\\
L160&\texttt{DirectionLocal}&\href{\repo/blob/\pin/DirectionLocal.lean\#L40}{\texttt{active\_long}}\\
L161&\texttt{DirectionLocal}&\href{\repo/blob/\pin/DirectionLocal.lean\#L72}{\texttt{short\_cost}}\\
L162&\texttt{DirectionLocal}&\href{\repo/blob/\pin/DirectionLocal.lean\#L89}{\texttt{long\_cost}}\\
L163&\texttt{DirectionLocal}&\href{\repo/blob/\pin/DirectionLocal.lean\#L107}{\texttt{directional}}\\
L164&\texttt{Directional}&\href{\repo/blob/\pin/Directional.lean\#L15}{\texttt{pair\_cost}}\\
L165&\texttt{Directional}&\href{\repo/blob/\pin/Directional.lean\#L27}{\texttt{dir\_estimate}}\\
L166&\texttt{Gap780}&\href{\repo/blob/\pin/Gap780.lean\#L6}{\texttt{pow240}}\\
L167&\texttt{Gap780}&\href{\repo/blob/\pin/Gap780.lean\#L14}{\texttt{delta780\_mod}}\\
L168&\texttt{Gap780}&\href{\repo/blob/\pin/Gap780.lean\#L25}{\texttt{deltas\_congruent780}}\\
L169&\texttt{Pure780}&\href{\repo/blob/\pin/Pure780.lean\#L8}{\texttt{noTwoFourth780}}\\
L170&\texttt{Pure780}&\href{\repo/blob/\pin/Pure780.lean\#L22}{\texttt{notBothDeltaOne780}}\\
L171&\texttt{PureCert780}&\href{\repo/blob/\pin/PureCert780.lean\#L4}{\texttt{ok}}\\
L172&\texttt{PureCheck780}&\href{\repo/blob/\pin/PureCheck780.lean\#L7}{\texttt{mem\_roots}}\\
L173&\texttt{PureCheck780}&\href{\repo/blob/\pin/PureCheck780.lean\#L14}{\texttt{mem\_odds}}\\
L174&\texttt{PureCheck780}&\href{\repo/blob/\pin/PureCheck780.lean\#L25}{\texttt{hit}}\\
L175&\texttt{PureCheck780}&\href{\repo/blob/\pin/PureCheck780.lean\#L41}{\texttt{mayHit\_of\_mem}}\\
L176&\texttt{PureCheck780}&\href{\repo/blob/\pin/PureCheck780.lean\#L53}{\texttt{excluded}}\\
L177&\texttt{Residues780}&\href{\repo/blob/\pin/Residues780.lean\#L5}{\texttt{full\_even\_sixteen780}}\\
L178&\texttt{RootCaps}&\href{\repo/blob/\pin/RootCaps.lean\#L13}{\texttt{root\_toll}}\\
L179&\texttt{RootCaps}&\href{\repo/blob/\pin/RootCaps.lean\#L37}{\texttt{root\_cofactor}}\\
L180&\texttt{RootCaps}&\href{\repo/blob/\pin/RootCaps.lean\#L103}{\texttt{diff\_cap}}\\
L181&\texttt{Roots780}&\href{\repo/blob/\pin/Roots780.lean\#L10}{\texttt{odd\_square\_caps780}}\\
L182&\texttt{Split780}&\href{\repo/blob/\pin/Split780.lean\#L10}{\texttt{good\_left}}\\
L183&\texttt{Split780}&\href{\repo/blob/\pin/Split780.lean\#L16}{\texttt{good\_pair}}\\
L184&\texttt{Split780}&\href{\repo/blob/\pin/Split780.lean\#L20}{\texttt{good\_full}}\\
L185&\texttt{Split780}&\href{\repo/blob/\pin/Split780.lean\#L25}{\texttt{good\_times16}}\\
L186&\texttt{Split780}&\href{\repo/blob/\pin/Split780.lean\#L36}{\texttt{factors}}\\
L187&\texttt{Split780}&\href{\repo/blob/\pin/Split780.lean\#L68}{\texttt{q\_odd}}\\
L188&\texttt{Split780}&\href{\repo/blob/\pin/Split780.lean\#L80}{\texttt{full\_oddQ}}\\
L189&\texttt{SqClose}&\href{\repo/blob/\pin/SqClose.lean\#L9}{\texttt{no\_odd\_square\_pair780}}\\
L190&\texttt{SqCore}&\href{\repo/blob/\pin/SqCore.lean\#L6}{\texttt{congr\_search}}\\
L191&\texttt{SqCore}&\href{\repo/blob/\pin/SqCore.lean\#L13}{\texttt{raw\_of\_run}}\\
L192&\texttt{SqFinite}&\href{\repo/blob/\pin/SqFinite.lean\#L5}{\texttt{complete}}\\
L193&\texttt{SqJoin}&\href{\repo/blob/\pin/SqJoin.lean\#L146}{\texttt{joinRows}}\\
L194&\texttt{SqJoin}&\href{\repo/blob/\pin/SqJoin.lean\#L151}{\texttt{checked}}\\
L195&\texttt{SqLists}&\href{\repo/blob/\pin/SqLists.lean\#L8}{\texttt{odd\_eq}}\\
L196&\texttt{SqLists}&\href{\repo/blob/\pin/SqLists.lean\#L9}{\texttt{even\_eq}}\\
L197&\texttt{SqPrime}&\href{\repo/blob/\pin/SqPrime.lean\#L8}{\texttt{test\_safe}}\\
L198&\texttt{SqPrime}&\href{\repo/blob/\pin/SqPrime.lean\#L17}{\texttt{pack\_safe}}\\
L199&\texttt{SqPrime}&\href{\repo/blob/\pin/SqPrime.lean\#L29}{\texttt{squarefree\_P}}\\
L200&\texttt{SqPrime}&\href{\repo/blob/\pin/SqPrime.lean\#L31}{\texttt{prod\_square}}\\
L201&\texttt{SqPrimeBools}&\href{\repo/blob/\pin/SqPrimeBools.lean\#L14}{\texttt{checked\_pack}}\\
L202&\texttt{SqProof}&\href{\repo/blob/\pin/SqProof.lean\#L5}{\texttt{safe}}\\
L203&\texttt{SqProof}&\href{\repo/blob/\pin/SqProof.lean\#L24}{\texttt{mem\_move}}\\
L204&\texttt{SqProof}&\href{\repo/blob/\pin/SqProof.lean\#L27}{\texttt{conclude}}\\
L205&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L8}{\texttt{covered}}\\
L206&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L14}{\texttt{cov8}}\\
L207&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L16}{\texttt{cov315}}\\
L208&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L18}{\texttt{cov143}}\\
L209&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L20}{\texttt{cov323}}\\
L210&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L22}{\texttt{cov667}}\\
L211&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L24}{\texttt{cov1147}}\\
L212&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L26}{\texttt{cov41}}\\
L213&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L28}{\texttt{cov43}}\\
L214&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L30}{\texttt{cov47}}\\
L215&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L32}{\texttt{cov53}}\\
L216&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L34}{\texttt{cov59}}\\
L217&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L36}{\texttt{cov61}}\\
L218&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L52}{\texttt{keep\_square}}\\
L219&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L69}{\texttt{trial\_ok}}\\
L220&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L80}{\texttt{search\_ok}}\\
L221&\texttt{SquareCheck780}&\href{\repo/blob/\pin/SquareCheck780.lean\#L92}{\texttt{shape\_ok}}\\
L222&\texttt{SquareShape780}&\href{\repo/blob/\pin/SquareShape780.lean\#L7}{\texttt{root\_full}}\\
L223&\texttt{SquareShape780}&\href{\repo/blob/\pin/SquareShape780.lean\#L16}{\texttt{root\_shape}}\\
L224&\texttt{SquareShape780}&\href{\repo/blob/\pin/SquareShape780.lean\#L56}{\texttt{mem\_evens}}\\
L225&\texttt{SquareShape780}&\href{\repo/blob/\pin/SquareShape780.lean\#L70}{\texttt{mem\_odds}}\\
L226&\texttt{SquareShape780}&\href{\repo/blob/\pin/SquareShape780.lean\#L86}{\texttt{halves\_good}}\\
L227&\texttt{SquareShape780}&\href{\repo/blob/\pin/SquareShape780.lean\#L101}{\texttt{reduce}}\\
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 5. Residue and type coverage}\\*
L228&\texttt{Direct74}&\href{\repo/blob/\pin/Direct74.lean\#L16}{\texttt{direct\_exclusion}}\\
L229&\texttt{Direct74}&\href{\repo/blob/\pin/Direct74.lean\#L42}{\texttt{tinyWeight}}\\
L230&\texttt{Direct74}&\href{\repo/blob/\pin/Direct74.lean\#L52}{\texttt{direct\_close}}\\
L231&\texttt{Labels74}&\href{\repo/blob/\pin/Labels74.lean\#L12}{\texttt{labels\_complete}}\\
L232&\texttt{Labels74}&\href{\repo/blob/\pin/Labels74.lean\#L22}{\texttt{Pending}}\\
L233&\texttt{Labels74}&\href{\repo/blob/\pin/Labels74.lean\#L25}{\texttt{of\_labels}}\\
L234&\texttt{Push74}&\href{\repo/blob/\pin/Push74.lean\#L17}{\texttt{push}}\\
L235&\texttt{Rows74}&\href{\repo/blob/\pin/Rows74.lean\#L10}{\texttt{keep\_ok}}\\
L236&\texttt{Rows74}&\href{\repo/blob/\pin/Rows74.lean\#L36}{\texttt{factors\_ok}}\\
L237&\texttt{Rows74}&\href{\repo/blob/\pin/Rows74.lean\#L51}{\texttt{cover}}\\
L238&\texttt{Rows74}&\href{\repo/blob/\pin/Rows74.lean\#L105}{\texttt{flatten\_chunks}}\\
L239&\texttt{Rows74}&\href{\repo/blob/\pin/Rows74.lean\#L122}{\texttt{values\_eq}}\\
L240&\texttt{Stream74}&\href{\repo/blob/\pin/Stream74.lean\#L28}{\texttt{trim\_ok}}\\
L241&\texttt{Stream74}&\href{\repo/blob/\pin/Stream74.lean\#L42}{\texttt{read\_ok}}\\
L242&\texttt{Stream74}&\href{\repo/blob/\pin/Stream74.lean\#L60}{\texttt{load\_ok}}\\
L243&\texttt{Stream74}&\href{\repo/blob/\pin/Stream74.lean\#L84}{\texttt{run\_ok}}\\
L244&\texttt{Stream74}&\href{\repo/blob/\pin/Stream74.lean\#L107}{\texttt{chain\_ok}}\\
L245&\texttt{Stream74}&\href{\repo/blob/\pin/Stream74.lean\#L117}{\texttt{assemble}}\\
L246&\texttt{Union74}&\href{\repo/blob/\pin/Union74.lean\#L5}{\texttt{bound\_root}}\\
L247&\texttt{Union74}&\href{\repo/blob/\pin/Union74.lean\#L18}{\texttt{to\_zero}}\\
L248&\texttt{ab.Empty780}&\href{\repo/blob/\pin/ab/Empty780.lean\#L8}{\texttt{sixth}}\\
L249&\texttt{ab.Empty780}&\href{\repo/blob/\pin/ab/Empty780.lean\#L14}{\texttt{possible\_of\_member}}\\
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 6. Block and mask certificates}\\*
L250&\texttt{A11T2U2Clear}&\href{\repo/blob/\pin/A11T2U2Clear.lean\#L10}{\texttt{A11T2U2Clear}}\\
L251&\texttt{A13T2U2Clear}&\href{\repo/blob/\pin/A13T2U2Clear.lean\#L10}{\texttt{A13T2U2Clear}}\\
L252&\texttt{A7T2U2Clear}&\href{\repo/blob/\pin/A7T2U2Clear.lean\#L10}{\texttt{A7T2U2Clear}}\\
L253&\texttt{A9T1U2Clear}&\href{\repo/blob/\pin/A9T1U2Clear.lean\#L10}{\texttt{A9T1U2Clear}}\\
L254&\texttt{ADCertified}&\href{\repo/blob/\pin/ADCertified.lean\#L8}{\texttt{certified}}\\
L255&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L7}{\texttt{same5}}\\
L256&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L8}{\texttt{same7}}\\
L257&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L9}{\texttt{same11}}\\
L258&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L10}{\texttt{same13}}\\
L259&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L11}{\texttt{same17}}\\
L260&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L12}{\texttt{same19}}\\
L261&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L13}{\texttt{same23}}\\
L262&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L14}{\texttt{same29}}\\
L263&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L15}{\texttt{same31}}\\
L264&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L16}{\texttt{same37}}\\
L265&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L17}{\texttt{same41}}\\
L266&\texttt{Agrees}&\href{\repo/blob/\pin/Agrees.lean\#L18}{\texttt{same43}}\\
L267&\texttt{B1T0U2Clear}&\href{\repo/blob/\pin/B1T0U2Clear.lean\#L10}{\texttt{B1T0U2Clear}}\\
L268&\texttt{B5T2U2Clear}&\href{\repo/blob/\pin/B5T2U2Clear.lean\#L10}{\texttt{B5T2U2Clear}}\\
L269&\texttt{BDCertified}&\href{\repo/blob/\pin/BDCertified.lean\#L8}{\texttt{certified}}\\
L270&\texttt{Batch}&\href{\repo/blob/\pin/Batch.lean\#L4}{\texttt{walk\_eq}}\\
L271&\texttt{Batch}&\href{\repo/blob/\pin/Batch.lean\#L8}{\texttt{same}}\\
L272&\texttt{Batch}&\href{\repo/blob/\pin/Batch.lean\#L12}{\texttt{works}}\\
L273&\texttt{Bridges}&\href{\repo/blob/\pin/Bridges.lean\#L13}{\texttt{revClear}}\\
L274&\texttt{Bridges}&\href{\repo/blob/\pin/Bridges.lean\#L33}{\texttt{forwardClear}}\\
L275&\texttt{C3T2U2Clear}&\href{\repo/blob/\pin/C3T2U2Clear.lean\#L10}{\texttt{C3T2U2Clear}}\\
L276&\texttt{C9T2U1Clear}&\href{\repo/blob/\pin/C9T2U1Clear.lean\#L10}{\texttt{C9T2U1Clear}}\\
L277&\texttt{CDCertified}&\href{\repo/blob/\pin/CDCertified.lean\#L8}{\texttt{certified}}\\
L278&\texttt{Even74}&\href{\repo/blob/\pin/Even74.lean\#L7}{\texttt{keepEven\_ok}}\\
L279&\texttt{Even74}&\href{\repo/blob/\pin/Even74.lean\#L38}{\texttt{scale\_ok}}\\
L280&\texttt{FDCertified}&\href{\repo/blob/\pin/FDCertified.lean\#L8}{\texttt{certified}}\\
L281&\texttt{ForwardClear74}&\href{\repo/blob/\pin/ForwardClear74.lean\#L12}{\texttt{bothForward}}\\
L282&\texttt{Job0R1T1U2End}&\href{\repo/blob/\pin/Job0R1T1U2End.lean\#L12}{\texttt{finished}}\\
L283&\texttt{Job0R1T2U1End}&\href{\repo/blob/\pin/Job0R1T2U1End.lean\#L10}{\texttt{finished}}\\
L284&\texttt{Job0R1T2U2End}&\href{\repo/blob/\pin/Job0R1T2U2End.lean\#L12}{\texttt{finished}}\\
L285&\texttt{Job0R9T2U2End}&\href{\repo/blob/\pin/Job0R9T2U2End.lean\#L9}{\texttt{finished}}\\
L286&\texttt{Job1R1T1U2End}&\href{\repo/blob/\pin/Job1R1T1U2End.lean\#L23}{\texttt{finished}}\\
L287&\texttt{Job1R1T2U1End}&\href{\repo/blob/\pin/Job1R1T2U1End.lean\#L16}{\texttt{finished}}\\
L288&\texttt{Job1R1T2U2End}&\href{\repo/blob/\pin/Job1R1T2U2End.lean\#L23}{\texttt{finished}}\\
L289&\texttt{Job1R9T2U2End}&\href{\repo/blob/\pin/Job1R9T2U2End.lean\#L10}{\texttt{finished}}\\
L290&\texttt{L0Audit}&\href{\repo/blob/\pin/L0Audit.lean\#L10}{\texttt{stream\_hit}}\\
L291&\texttt{L0Audit}&\href{\repo/blob/\pin/L0Audit.lean\#L28}{\texttt{pass\_safe}}\\
L292&\texttt{L0Audit}&\href{\repo/blob/\pin/L0Audit.lean\#L42}{\texttt{pass\_single}}\\
L293&\texttt{L0Audit}&\href{\repo/blob/\pin/L0Audit.lean\#L45}{\texttt{concat}}\\
L294&\texttt{L0Audit}&\href{\repo/blob/\pin/L0Audit.lean\#L54}{\texttt{merge}}\\
L295&\texttt{L0Audit}&\href{\repo/blob/\pin/L0Audit.lean\#L60}{\texttt{empty}}\\
L296&\texttt{L0Fetch}&\href{\repo/blob/\pin/L0Fetch.lean\#L11}{\texttt{fetch\_correct}}\\
L297&\texttt{L0Glue}&\href{\repo/blob/\pin/L0Glue.lean\#L7}{\texttt{combine}}\\
L298&\texttt{L0Grid}&\href{\repo/blob/\pin/L0Grid.lean\#L18}{\texttt{aux\_covers}}\\
L299&\texttt{L0Grid}&\href{\repo/blob/\pin/L0Grid.lean\#L41}{\texttt{upto\_covers}}\\
L300&\texttt{L0Grid}&\href{\repo/blob/\pin/L0Grid.lean\#L62}{\texttt{fit\_implies}}\\
L301&\texttt{L0Grid}&\href{\repo/blob/\pin/L0Grid.lean\#L86}{\texttt{represents\_part}}\\
L302&\texttt{L0Grid}&\href{\repo/blob/\pin/L0Grid.lean\#L95}{\texttt{represents\_merge}}\\
L303&\texttt{L0Grid}&\href{\repo/blob/\pin/L0Grid.lean\#L102}{\texttt{represents\_empty}}\\
L304&\texttt{L0Layout}&\href{\repo/blob/\pin/L0Layout.lean\#L70}{\texttt{grid\_ok}}\\
L305&\texttt{L0Link}&\href{\repo/blob/\pin/L0Link.lean\#L7}{\texttt{in\_domain}}\\
L306&\texttt{L0Ready}&\href{\repo/blob/\pin/L0Ready.lean\#L19}{\texttt{goodE\_ok}}\\
L307&\texttt{L0Shapes}&\href{\repo/blob/\pin/L0Shapes.lean\#L63}{\texttt{represented}}\\
L308&\texttt{LeftCore15}&\href{\repo/blob/\pin/LeftCore15.lean\#L33}{\texttt{evaluate}}\\
L309&\texttt{LeftEnd15}&\href{\repo/blob/\pin/LeftEnd15.lean\#L23}{\texttt{finished}}\\
L310&\texttt{LeftSource15}&\href{\repo/blob/\pin/LeftSource15.lean\#L10}{\texttt{sourceX}}\\
L311&\texttt{LeftSource15}&\href{\repo/blob/\pin/LeftSource15.lean\#L15}{\texttt{sourceY}}\\
L312&\texttt{LeftSource15}&\href{\repo/blob/\pin/LeftSource15.lean\#L20}{\texttt{complete}}\\
L313&\texttt{Pieces}&\href{\repo/blob/\pin/Pieces.lean\#L9}{\texttt{step}}\\
L314&\texttt{Pieces}&\href{\repo/blob/\pin/Pieces.lean\#L14}{\texttt{last}}\\
L315&\texttt{Pieces}&\href{\repo/blob/\pin/Pieces.lean\#L17}{\texttt{fromAll}}\\
L316&\texttt{Pieces}&\href{\repo/blob/\pin/Pieces.lean\#L19}{\texttt{matchList}}\\
L317&\texttt{Sound}&\href{\repo/blob/\pin/Sound.lean\#L7}{\texttt{probe\_ok}}\\
L318&\texttt{Sound}&\href{\repo/blob/\pin/Sound.lean\#L34}{\texttt{col\_ok}}\\
L319&\texttt{Sound}&\href{\repo/blob/\pin/Sound.lean\#L53}{\texttt{inspect}}\\
L320&\texttt{Sound}&\href{\repo/blob/\pin/Sound.lean\#L60}{\texttt{no\_pair}}\\
L321&\texttt{ab.Assemble15}&\href{\repo/blob/\pin/ab/Assemble15.lean\#L225}{\texttt{finished}}\\
L322&\texttt{ab.Diff780}&\href{\repo/blob/\pin/ab/Diff780.lean\#L17}{\texttt{shrink\_live}}\\
L323&\texttt{ab.Diff780}&\href{\repo/blob/\pin/ab/Diff780.lean\#L58}{\texttt{project\_live}}\\
L324&\texttt{ab.Diff780}&\href{\repo/blob/\pin/ab/Diff780.lean\#L94}{\texttt{gather\_live}}\\
L325&\texttt{ab.Diff780}&\href{\repo/blob/\pin/ab/Diff780.lean\#L111}{\texttt{sig\_live}}\\
L326&\texttt{ab.Direct780}&\href{\repo/blob/\pin/ab/Direct780.lean\#L11}{\texttt{Hit}}\\
L327&\texttt{ab.Direct780}&\href{\repo/blob/\pin/ab/Direct780.lean\#L90}{\texttt{direct\_of\_clear}}\\
L328&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L12}{\texttt{test\_power}}\\
L329&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L24}{\texttt{walk\_ok}}\\
L330&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L45}{\texttt{walk\_power}}\\
L331&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L52}{\texttt{ok4\_1040}}\\
L332&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L54}{\texttt{ok4\_493}}\\
L333&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L59}{\texttt{hit4\_ok}}\\
L334&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L65}{\texttt{ok5\_341}}\\
L335&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L67}{\texttt{ok5\_41}}\\
L336&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L69}{\texttt{ok5\_61}}\\
L337&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L75}{\texttt{hit5\_ok}}\\
L338&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L82}{\texttt{ok6\_504}}\\
L339&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L84}{\texttt{ok6\_247}}\\
L340&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L89}{\texttt{hit6\_ok}}\\
L341&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L95}{\texttt{ok7\_1247}}\\
L342&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L97}{\texttt{ok7\_71}}\\
L343&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L99}{\texttt{ok7\_113}}\\
L344&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L105}{\texttt{hit7\_ok}}\\
L345&\texttt{ab.FastCheck780}&\href{\repo/blob/\pin/ab/FastCheck780.lean\#L118}{\texttt{possible\_ok}}\\
L346&\texttt{ab.Link15}&\href{\repo/blob/\pin/ab/Link15.lean\#L28}{\texttt{on\_group}}\\
L347&\texttt{ab.Link15}&\href{\repo/blob/\pin/ab/Link15.lean\#L49}{\texttt{joined}}\\
L348&\texttt{ab.Source15}&\href{\repo/blob/\pin/ab/Source15.lean\#L12}{\texttt{xeq}}\\
L349&\texttt{ab.Source15}&\href{\repo/blob/\pin/ab/Source15.lean\#L17}{\texttt{yeq}}\\
L350&\texttt{ab.Source15}&\href{\repo/blob/\pin/ab/Source15.lean\#L22}{\texttt{by\_rows}}\\
L351&\texttt{ab.Source15}&\href{\repo/blob/\pin/ab/Source15.lean\#L48}{\texttt{full\_clear}}\\
L352&\texttt{ab.Strip780}&\href{\repo/blob/\pin/ab/Strip780.lean\#L15}{\texttt{pe}}\\
L353&\texttt{ab.Strip780}&\href{\repo/blob/\pin/ab/Strip780.lean\#L17}{\texttt{psq}}\\
L354&\texttt{ab.Strip780}&\href{\repo/blob/\pin/ab/Strip780.lean\#L24}{\texttt{divides}}\\
L355&\texttt{ab.Strip780}&\href{\repo/blob/\pin/ab/Strip780.lean\#L28}{\texttt{small}}\\
L356&\texttt{ab.Strip780}&\href{\repo/blob/\pin/ab/Strip780.lean\#L45}{\texttt{rest\_full}}\\
L357&\texttt{ab.Strip780}&\href{\repo/blob/\pin/ab/Strip780.lean\#L76}{\texttt{power}}\\
L358&\texttt{ab.Strip780}&\href{\repo/blob/\pin/ab/Strip780.lean\#L115}{\texttt{rest\_power}}\\
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 7. Large differences}\\*
L359&\texttt{Heavy74}&\href{\repo/blob/\pin/Heavy74.lean\#L7}{\texttt{fourth\_full}}\\
L360&\texttt{Heavy74}&\href{\repo/blob/\pin/Heavy74.lean\#L10}{\texttt{values\_full}}\\
L361&\texttt{LargeTail}&\href{\repo/blob/\pin/LargeTail.lean\#L15}{\texttt{large\_tail\_shape}}\\
L362&\texttt{LargeTail}&\href{\repo/blob/\pin/LargeTail.lean\#L67}{\texttt{largeTail}}\\
L363&\texttt{Search}&\href{\repo/blob/\pin/Search.lean\#L14}{\texttt{collect\_hit}}\\
L364&\texttt{Search}&\href{\repo/blob/\pin/Search.lean\#L36}{\texttt{reject\_eq}}\\
L365&\texttt{Sparse}&\href{\repo/blob/\pin/Sparse.lean\#L13}{\texttt{probe\_ok}}\\
L366&\texttt{Tail2}&\href{\repo/blob/\pin/Tail2.lean\#L29}{\texttt{pass2}}\\
L367&\texttt{Tail3}&\href{\repo/blob/\pin/Tail3.lean\#L29}{\texttt{pass3}}\\
L368&\texttt{Tail5}&\href{\repo/blob/\pin/Tail5.lean\#L29}{\texttt{pass5}}\\
L369&\texttt{Tail7}&\href{\repo/blob/\pin/Tail7.lean\#L29}{\texttt{pass7}}\\
L370&\texttt{TailCore}&\href{\repo/blob/\pin/TailCore.lean\#L14}{\texttt{tailPass}}\\
L371&\texttt{TailSource}&\href{\repo/blob/\pin/TailSource.lean\#L9}{\texttt{fromOdd}}\\
L372&\texttt{TailSource}&\href{\repo/blob/\pin/TailSource.lean\#L15}{\texttt{in\_tail}}\\
L373&\texttt{Tile}&\href{\repo/blob/\pin/Tile.lean\#L23}{\texttt{extend\_hit}}\\
L374&\texttt{Tile}&\href{\repo/blob/\pin/Tile.lean\#L58}{\texttt{window\_hit}}\\
\multicolumn{3}{@{}l}{\color{ink}\bfseries Section 8. Assembly}\\*
L375&\texttt{Exclusion780}&\href{\repo/blob/\pin/Exclusion780.lean\#L27}{\texttt{allLabels}}\\
L376&\texttt{Exclusion780}&\href{\repo/blob/\pin/Exclusion780.lean\#L44}{\texttt{obstruction}}\\
L377&\texttt{Reduce74}&\href{\repo/blob/\pin/Reduce74.lean\#L9}{\texttt{noEvenSum}}\\
L378&\texttt{Reduce74}&\href{\repo/blob/\pin/Reduce74.lean\#L12}{\texttt{noSquarePair}}\\
\end{longtable}
\end{document}